\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=26mm,bottom=25mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,fancyhdr,xcolor}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{coal}{HTML}{242424}
\definecolor{slate}{HTML}{494949}
\hypersetup{pdftitle={Planar projections at half dimension},
 pdfauthor={Mack Grenfell},
 pdfsubject={Developed and written with OpenAI Codex under Mack Grenfell's direction. No human mathematical review or peer review.},
 pdfkeywords={28A78, orthogonal projections, packing dimension, exceptional directions},
 linkcolor=coal,citecolor=coal,urlcolor=coal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{0pt}{-2.4ex plus -.5ex minus -.2ex}
 {1.1ex plus .2ex}{\large\bfseries\color{coal}}}
\makeatother
\newtheoremstyle{paper}{8pt}{8pt}{\itshape}{}{\color{coal}\bfseries}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\topic}[1]{\par\medskip\noindent{\color{coal}\bfseries #1.}\enspace}
\newcommand{\R}{\mathbb R}
\newcommand{\Hdim}{\dim_{\mathrm H}}
\newcommand{\Pdim}{\dim_{\mathrm P}}
\newcommand{\Bdim}{\mathop{\overline{\dim}}\nolimits_{\mathrm B}}
\newcommand{\I}{\mathcal I}
\newcommand{\cP}{\mathcal P}
\newcommand{\cT}{\mathcal T}
\newcommand{\eps}{\varepsilon}
\begin{document}
\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{23}{27}\selectfont\bfseries Planar projections at half dimension\par}
\vspace{9pt}
{\color{slate}Mack Grenfell\hfill 31 December 2026\par}
\vspace{12pt}
\small\textbf{Abstract.}
Let $K$ be an analytic planar set of Hausdorff dimension $0<t<2$.
The directions in which the orthogonal projection of $K$ has packing
dimension at most $t/2$ form a set of packing dimension zero.
For fixed $t$, the bound tends to zero uniformly in $K$ as the threshold decreases
to $t/2$ from above. This answers the limiting part of a question of
Orponen. The same estimate holds for a measure of lower Hausdorff
dimension at least $t$, even when each direction is tested on a different
set of positive measure. We rescale a narrow strip and use a transverse
projection to control the mass of balls after rescaling.\par
\endgroup

\section{How many projections can halve dimension?}
Write $\pi_\theta$ for orthogonal projection onto the line with direction
$\theta\in\R/\pi\mathbb Z$. For $K\subset\R^2$ put
\[
 E_K(s)=\{\theta:\Pdim\pi_\theta K\le s\}.
\]
For $\theta\ne\phi$ the pair $(\pi_\theta,\pi_\phi)$ gives invertible
coordinates, so $\Hdim K\le\Pdim\pi_\theta K+\Pdim\pi_\phi K$.
Indeed, by the cover formula in Section~\ref{reduce}, cover each image
by countably many pieces of upper box dimension at most its packing
dimension plus $\eps$. Products of pieces cover the coordinate image
of $K$. Multiplying interval covers bounds each product's upper box
dimension by the sum of the two bounds. Use countable stability of
Hausdorff dimension and let $\eps\downarrow0$. Thus below half the
Hausdorff dimension there is at most one exception. What happens at equality?

\begin{theorem}\label{sets}
Let $0<t<2$ and $0<\alpha<1$. There exists $b=b(t,\alpha)>0$ such
that every analytic $K\subset\R^2$ with $\Hdim K\ge t$ satisfies
\[
 \Pdim E_K(t/2+b)\le\alpha.
 \qquad\text{In particular,}\qquad
 \Pdim E_K(t/2)=0.
\]
\end{theorem}

For a Borel probability $\mu$ on $\R^2$ write
\[
 d_*(\mu)=\inf_{\mu(A)>0}\Hdim A,\qquad
 d_\mu(\theta)=\inf_{\mu(A)>0}\Pdim\pi_\theta A,
\]
where $A$ ranges over Borel sets. Thus $d_*(\mu)$ is the lower Hausdorff
dimension of $\mu$. The test set for $d_\mu$ can vary with $\theta$. Put $E_\mu(s)=\{\theta:d_\mu(\theta)\le s\}$.

\begin{theorem}\label{measures}
With the same parameters and the same $b$, every $\mu$ with
$d_*(\mu)\ge t$ satisfies
\[
 \Pdim E_\mu(t/2+b)\le\alpha,\qquad \Pdim E_\mu(t/2)=0.
\]
\end{theorem}

\topic{Earlier bounds}
For analytic $K$ with $\Hdim K=t\in(0,1]$, Orponen's second estimate in
\cite[Theorem~1.12]{o} gives $\Pdim E_K(t/2)\le t/2$.
See also Falconer \cite[\S3.2]{f}. Theorem~\ref{sets} answers the
last question in \cite[Question~7.1]{o} affirmatively. It does not give
a sharp rate or treat the union of all strict drops below $t$.
The source dimension matters. For every
$0<t<2$, Orponen \cite[Theorem~1.7]{o} constructed a compact set of
\emph{packing} dimension $t$ for which the directions giving packing
dimension exactly $t/2$ have packing dimension one.

Ren and Wang \cite[Theorem~1.2]{rw} bound the Hausdorff dimension
of the directions where the projected Hausdorff dimension is strictly
below $s$ by $\max(2s-\Hdim K,0)$ for Borel $K$ and
$0\le s\le\min(1,\Hdim K)$. Taking $s\downarrow t/2$ gives Hausdorff
dimension zero for $E_K(t/2)$ when $\Hdim K=t$ and $K$ is Borel.
Indeed $\Pdim\pi_\theta K\le t/2$ implies $\Hdim\pi_\theta K<s$ for
every $s>t/2$. The Hausdorff bound alone gives no packing bound.

\newpage
\topic{Regular sources}
Bushling \cite[Theorem~1.5]{bu} bounds the packing dimension of
exceptional directions under almost dimension conservation and equality
of Hausdorff and upper box dimensions, testing Hausdorff dimension on
the images. For measures of upper uniform entropy dimension $h$, Wu
\cite[Theorem~1.6 and (2.2)]{wu} obtains $d_\mu(\theta)=\min(1,h)$
outside a countable set. Here $d_\mu$ equals the lower packing dimension
of the projected measure. Pull back positive Borel sets for one inequality.
For the other, project a compact subset of positive mass inside each
witness $A$. Our general estimate gives no countability conclusion.

\topic{Proof strategy}
Positive packing dimension supplies many separated directions
at some scales, but they may cluster in a short interval. Expanding a
suitable interval to unit size gives the distribution needed for the
discrete theorem of Ren and Wang. The matching spatial change of coordinates
stretches a strip to a square. To retain the exponent $t$
in a ball estimate there, we use a transverse projection to count the fine
intervals needed to cover the preimage of a ball.

\section{A finite estimate for projections}\label{finite}
Use half-open dyadic intervals and squares throughout. Write $\I_m(F)$
for the intervals of length $2^{-m}$ meeting $F\subset\R$ and
$N_m(F)=\#\I_m(F)$. We use $p_a(x,y)=y+ax$. The symbol
$\lesssim$ allows fixed multiplicative constants independent of scale.

\begin{lemma}\label{inc}
Let $0<t<2$ and $0<\kappa<\min(1,t,2-t)$. There is a
$\rho=\rho(t,\kappa)>0$ with the following property. Fix $L\ge1$.
For all sufficiently small dyadic $\delta$ the following conditions
cannot hold simultaneously.
\begin{enumerate}
\setlength{\itemsep}{2pt}
\item A probability $\sigma$ on $[0,1)^2$ satisfies
$\sigma(B(z,r))\le\delta^{-\rho}r^t$ for all $z\in\R^2$ and
$\delta\le r\le1$.
\item A nonempty $\delta$-separated $D\subset(-1,1)$ satisfies
$\#(D\cap I)\le L |I|^\kappa\#D$ for every interval $I$ of
length $|I|\ge\delta$.
\item For each $c\in D$ there is a Borel $G_c\subset[0,1)^2$ with
$\sigma(G_c)\ge1/3$ such that $p_c(G_c)$ is covered by at most
$\delta^{-t/2-\kappa/8}$ intervals of length $\delta$.
\end{enumerate}
\end{lemma}

\begin{proof}
A finite nonempty family of dyadic $\delta$-squares is a
$(\delta,s,C)$-set if the fraction of its squares meeting any ball of
radius $r\in[\delta,1]$ is at most $Cr^s$. A dyadic tube is indexed by a
dyadic $\delta$-square in the parameter plane $(h,b)$ and is the union
of the lines $y=hx+b$ with parameters in that square. For tubes the
fraction is computed on their parameter squares.

By Ren and Wang \cite[Definitions~1.3, 2.2, 2.3, 3.1 and Theorem~4.1]{rw},
given $\eps>0$ there is $\xi=\xi(t,\kappa,\eps)>0$ such that the
following holds for sufficiently small dyadic $\delta$. Take a $(\delta,t,\delta^{-\xi})$-set $\cP$ of squares in $[0,1)^2$.
Assign to each square a $(\delta,\kappa,\delta^{-\xi})$-set of
$M$ tubes meeting it, with slopes in $[-1,1)$. The family $\cT$ of all assigned tubes satisfies
\begin{equation}\label{rw}
 \#\cT\gtrsim M\delta^{-\beta+\eps},\qquad
 \beta=\min\{t,(t+\kappa)/2,1\}=(t+\kappa)/2.
\end{equation}
The fraction counts the cells meeting the intersection of their union
with the test ball, as required in \cite{rw}. Take
$\eps=\kappa/8$ and $0<\rho<\xi/2$.

Suppose the three conditions hold and put $d=\#D$. Let $H$ consist
of the points in at least $d/6$ of the sets $G_c$. Then
$d/3\le\sum_c\sigma(G_c)\le d\sigma(H)+(d/6)(1-\sigma(H))$, so
$\sigma(H)\ge1/5$. Squares of mass
below $\delta^3$ together have mass at most $\delta$. Group the
remaining squares meeting $H$ by masses in $[w,2w)$ for dyadic $w$.
There are $O(\log(1/\delta))$ classes, so some class $\cP$ has
$w\#\cP\gtrsim 1/\log(1/\delta)$. Its squares meeting $B(z,r)$
are contained in $B(z,3r)$. Their fraction is at most
\[
 \frac{\sigma(B(z,3r))}{w\#\cP}
 \lesssim \log(1/\delta)\,\delta^{-\rho}r^t
 \le \delta^{-\xi}r^t
\]
for small enough $\delta$, using total mass one if $3r>1$.

For each $Q\in\cP$ choose $z_Q\in H\cap Q$ and
$M=\lceil d/6\rceil$ slopes $c$ with $z_Q\in G_c$. Use the
parameter square containing $(-c,p_c(z_Q))$. Its tube contains $z_Q$.
Separation and the half-open convention make the slope intervals
distinct. A ball of radius $r\ge\delta$ in parameter space can meet
only squares whose chosen slopes lie in an interval of length at most
$4r$ after reflection. As $M\ge d/6$, the fraction is $\le6L(4r)^\kappa\le\delta^{-\xi}r^\kappa$
for fixed $L$ and small $\delta$.

For each $c$ the intercepts lie in $p_c(G_c)$, and each interval in
its cover meets at most three dyadic intervals of length $\delta$.
Thus \eqref{rw} gives
\[
 d\,\delta^{-t/2-3\kappa/8}\lesssim\#\cT
 \le 3d\,\delta^{-t/2-\kappa/8},
\]
a contradiction for small $\delta$.
\end{proof}

\section{Common restrictions and a choice of scale}\label{reduce}
Fix $t,\alpha$ as in Theorem~\ref{sets}. Choose
\begin{equation}\label{params}
 \kappa=\tfrac14\min\{\alpha,t,2-t\},\qquad
 0<\eta<t/10,\qquad
 \frac{40\eta}{\alpha}<\min\{\rho,\kappa/8\},\qquad b=\eta/2,
\end{equation}
where $\rho$ is from Lemma~\ref{inc}. Write $v=t/2+\eta$.

We use the countable-cover definition of packing dimension
\cite[Definition~2.2]{o},
\[
 \Pdim F=\inf_{F\subset\bigcup_j F_j}\ \sup_j\Bdim F_j
\]
with bounded pieces. Combining covers gives countable stability.
No measurability of the directions will be needed. For bounded subsets of the line,
$\Bdim F=\limsup_{m\to\infty}m^{-1}\log_2 N_m(F)$ for $F\ne\varnothing$.
Closing a bounded piece preserves its upper box dimension, since at most
the neighbouring cells are added at each scale. We may thus take compact
pieces. Bi-Lipschitz changes preserve both dimensions, since they change
covering radii by bounded factors.

\begin{lemma}\label{common}
If either asserted bound at $t/2+b$ fails, there are a probability
$\nu$ on $[0,1)^2$, $u\in[0,1)$, $S\subset[0,1)$ with
$\Pdim S>\alpha$ and $\inf_{a\in S}|u-a|>0$, and constants $F,C<\infty$
such that
\begin{align}
 \nu(B(z,r))&\le F r^{t-\eta} &&(r>0),\label{frost}\\
 \nu(A_a)&>0.99,\qquad N_m(p_a(A_a))\le C2^{vm}
 &&(a\in S\cup\{u\},\ m\ge0) .\label{bins}
\end{align}
Here the $A_a$ are Borel subsets of the square.
\end{lemma}

\begin{proof}
In the set case, take a compact subset of $K$ of dimension greater
than $t-\eta$ by Davies \cite[Corollary~2]{d}, then a probability satisfying \eqref{frost} on it by Frostman's lemma
\cite[Theorem~8.8]{m}. In each exceptional direction the whole
compact set projects to packing dimension at most $t/2+b<v$.

In the measure case every exceptional direction has a Borel witness
of positive mass with projected packing dimension strictly below $v$,
since $d_\mu(\theta)\le t/2+b<v$ even if the infimum is not attained. We first cover almost all of $\mu$ by
countably many pieces on which the restriction satisfies a ball bound
of exponent $s=t-\eta$. Indeed at level $j$ there are at most $2^{sj}$
dyadic squares of mass greater than $2^{-sj}$. The limsup of their
unions has Hausdorff dimension at most $s$, since for every $h>s$
the sum of the $h$-powers of their diameters beyond level $J$ is
$O_h(\sum_{j\ge J}2^{(s-h)j})$. This Borel limsup is null by the
hypothesis on $d_*(\mu)$. On the piece avoiding all such squares
from level $J$ onwards, the restricted mass of every level-$j$ square
is at most $2^{-sj}$ for $j\ge J$. A ball of comparable radius meets
boundedly many such squares. A larger constant covers the coarser scales.

Intersect the pieces with a countable cover by bounded squares.
Each witness has positive mass on some piece, so one piece works for
directions of packing dimension greater than $\alpha$. Restrict the
witnesses to that piece and normalize its measure.

In both cases we can retain packing dimension greater than $\alpha$
in one of finitely many rotated charts with directions represented by $(a,1)$,
$0\le a<1$. This parametrization is bi-Lipschitz since the derivative
of $\arctan a$ lies in $[1/2,1]$. The scalar orthogonal projection is
$p_a/\sqrt{1+a^2}$. A fixed translation and dilation place the bounded
piece inside $[0,1)^2$ without changing projected dimensions. Denote
the resulting probability by $\omega$.

For each retained $a$, cover the $p_a$-image of its witness by countably many
compact sets of upper box dimension strictly below $v$. One preimage
meets the witness in a Borel set $W_a$ of positive $\omega$-mass.
Consequently $N_m(p_a(W_a))\le C_a2^{vm}$ for all $m\ge0$, with the
finitely many initial levels absorbed into $C_a$. Compare the reduction
in \cite[Lemma~4.5]{o} for a common source set.

By regularity, for each $a$ there is a finite union $U$ of rational
open rectangles with $\omega(U\mathbin{\triangle}W_a)<\omega(W_a)/200$.
Indeed one can cover a compact inner approximation by finitely many
such rectangles inside an open outer approximation. Then
$\omega(U\setminus W_a)<0.01\omega(U)$. The choices of $U$ and of
an integer upper bound $C$ for $C_a$ are countable. Fix both while
retaining packing dimension greater than $\alpha$. Set
$\nu=\omega|_U/\omega(U)$ and $A_a=U\cap W_a$. The ball constant grows by at most $1/\omega(U)$, giving
\eqref{frost} and \eqref{bins} on the retained slopes. Pick one of
them as $u$. The rest are covered by the countably many conditions
$|a-u|\ge1/j$, $j\ge1$. One gives the desired $S$.
\end{proof}

\begin{lemma}\label{zoom}
For the $S$ of Lemma~\ref{common} and arbitrarily large integers $n$, there exist a dyadic interval
$I\subset[0,1)$ of length $\lambda=2^{-\ell}$ and a nonempty finite
$D_0\subset S\cap I$ such that $N=n-\ell\ge\alpha n/2$. For any
$a_0\in D_0$, the set
\[
 D=\{(a-a_0)/\lambda:a\in D_0\}\subset(-1,1)
\]
satisfies condition~2 of Lemma~\ref{inc} for $\delta=2^{-N}$ with
a constant independent of $n$.
\end{lemma}

\begin{proof}
Since $\Bdim S>\alpha$, for arbitrarily large $n$ there is a
$2^{-n}$-separated $P\subset S$ with $\#P\ge2^{\alpha n}$. Indeed a
maximal separated set covers $S$ by balls of radius $2^{-n}$, each
meeting at most four level-$n$ intervals, and the strict excess absorbs
this factor. Maximize $2^{\kappa\ell}\#(P\cap I)$ over dyadic intervals
at levels $0\le\ell\le n$, and put $D_0=P\cap I$. Comparing with $[0,1)$ gives the lower bound below.
Separation in the half-open interval gives the upper bound,
\[
 2^N\ge\#D_0\ge 2^{\alpha n-\kappa\ell},
\]
so $N\ge(\alpha-\kappa)n\ge\alpha n/2$. Separation rescales to $\delta$. For
$\delta\le r\le1$, choose $j\le N$ with $r\le2^{-j}<2r$. An interval
of length $r$ pulls back to one meeting at most three descendants
of $I$ at level $\ell+j$. Each contains at most
$2^{-\kappa j}\#D_0$ points by maximality. This gives the required
fraction bound, which is trivial for $r>1$.
\end{proof}

\section{Mass in a rescaled strip}\label{strip}
Assume the conclusion of Lemma~\ref{common} and use the choices
in Lemma~\ref{zoom}. All implicit constants may now depend on
$F,C$ and the fixed separation from $u$, but are uniform in $n$
and $a_0$. Put $X=p_u$, $Y=p_{a_0}$ and
$B=A_u\cap A_{a_0}$, so $\nu(B)>0.98$.

For level-$m$ intervals $I_1,I_2$ with $0\le m\le n$, we have
\begin{equation}\label{pair}
 \nu\{X\in I_1,\ Y\in I_2\}\lesssim 2^{-tm+\eta n}.
\end{equation}
In fact $x=(X-Y)/(u-a_0)$ and $y=Y-a_0x$, so the preimage has
diameter $O(2^{-m})$ and \eqref{frost} applies. Summing over the
at most $C2^{vm}$ possible bins of the other coordinate on $B$ gives
\begin{equation}\label{single}
 \nu(B\cap\{Z\in I_1\})\lesssim 2^{-tm/2+2\eta n}
 \qquad (Z=X\text{ or }Y).
\end{equation}

For a level-$\ell$ interval $J=[q,q+\lambda)$ define the map
\[
 T_J(x,y)=\left(x,\frac{Y(x,y)-q}{\lambda}\right).
\]
It sends $[0,1)^2\cap\{Y\in J\}$ into $[0,1)^2$. We discard a small
amount of mass once for all the radii in the new coordinates.

\begin{lemma}\label{stripmass}
For all sufficiently large chosen $n$ there is a Borel set $R\subset B$
of mass greater than $0.97$ with the following property. Write
$R_J=R\cap\{Y\in J\}$ and $w_J=\nu(R_J)$. For every $J$ with $w_J>0$,
the probability
$\sigma_J=(T_J)_\#(\nu|_{R_J}/w_J)$ satisfies
\begin{equation}\label{ball}
 \sigma_J(B(z,r))\le\delta^{-\rho}r^t
 \qquad(\delta\le r\le1).
\end{equation}
\end{lemma}

\begin{proof}
For each $0\le k\le N$, discard from $B$ the points whose level-$k$
$X$-interval contains more than $2^{t\ell/2+6\eta n}$ descendants
at level $k+\ell$ meeting $X(A_u)$. By \eqref{bins} the number of
discarded parent intervals at this level is at most
\[
 C2^{v(k+\ell)-t\ell/2-6\eta n}\le C2^{tk/2-5\eta n}.
\]
Using \eqref{single} at level $k$ and summing over $k$ bounds the
mass lost by $O((n+1)2^{-3\eta n})$. Next split the remainder by
$Y\in J$ and discard strips of remaining mass below
$2^{-t\ell/2-3\eta n}$. There are at most $C2^{v\ell}$ occupied
strips by \eqref{bins}, so this costs $O(2^{-2\eta n})$. The remaining
set $R$ has the stated mass.

Consider a ball of radius $2^{-k}$ in the new square. In its preimage,
$Y$ varies by at most $2\lambda 2^{-k}$ and $X=Y+(u-a_0)x$ varies
by at most $4\cdot2^{-k}$. Thus $Y$ uses boundedly many intervals
at level $k+\ell$, while $X$ uses boundedly many at level $k$.
Each such $X$-interval meeting $X(R_J)$ has at most
$2^{t\ell/2+6\eta n}$ relevant descendants. Applying \eqref{pair} to
each fine pair and dividing by $w_J$ gives
\begin{equation}\label{cancel}
 \sigma_J(B(z,2^{-k}))
 \lesssim
 \underbrace{2^{t\ell/2+6\eta n}}_{\text{descendants}}\,
 \underbrace{2^{-t(k+\ell)+\eta n}}_{\text{mass per pair}}\,
 \underbrace{2^{t\ell/2+3\eta n}}_{\text{normalization}}
 =2^{-tk+10\eta n}.
\end{equation}
The factors involving $\ell$ cancel. Round $r$ up to a dyadic radius
at most $2r$. Since $N\ge\alpha n/2$, \eqref{params} gives
$10\eta n\le20\eta N/\alpha<\rho N/2$, so the spare factor $2^{\rho N/2}$ absorbs all
fixed constants in \eqref{ball} for large $n$.
\end{proof}

\section{Finding one strip for many directions}

\begin{proof}[Proof of Theorems~\ref{sets} and~\ref{measures}]
Suppose one of the bounds at $t/2+b$ fails. Apply
Lemmas~\ref{common}--\ref{stripmass} and consider only strips with
$w_J>0$. For $a\in D_0$ and $Y\in J$ we have
$p_a=Y+(a-a_0)x\in J^*=[q-\lambda,q+2\lambda]$ on the unit square.
For a fixed $a$, call a strip expensive if
\[
 N_n\big(p_a(A_a)\cap J^*\big)>2^{tN/2+6\eta n}.
\]
Each level-$n$ interval meets at most five of the enlarged intervals
$J^*$ since $2^{-n}\le\lambda$. By \eqref{bins} there are at most
$5C2^{vn-tN/2-6\eta n}=5C2^{t\ell/2-5\eta n}$ expensive strips.
Their combined weight is $O(2^{-3\eta n})$ by \eqref{single} with
$Z=Y$ and $m=\ell$.

For the same $a$, if $\nu(R_J\cap A_a)<w_J/3$ then
$\nu(R_J\setminus A_a)>2w_J/3$. Such strips have combined weight
at most $\tfrac32\nu(A_a^c)<0.015$. Call $(J,a)$ good if
neither loss occurs. Since $\sum_J w_J>0.97$, for some fixed $C'$
and all sufficiently large $n$,
\[
 \sum_J w_J\,\#\{a\in D_0:(J,a)\text{ is good}\}
 \ \ge\ \#D_0\big(\nu(R)-0.015-C'2^{-3\eta n}\big)
 \ >\ \tfrac12\#D_0\sum_J w_J .
\]
Fix a strip with at least half the slopes good. Their rescaled slopes
$c=(a-a_0)/\lambda$ still obey condition~2 of Lemma~\ref{inc}, with
at most twice the original constant. On this strip
\[
 p_c(T_J(x,y))=\frac{Y-q}{\lambda}+cx=\frac{p_a(x,y)-q}{\lambda}.
\]
Since $T_J$ is invertible affine, $T_J(R_J\cap A_a)$ is Borel. It has
$\sigma_J$-mass at least $1/3$. Its $p_c$-projection needs at most
$2^{tN/2+6\eta n}\le\delta^{-t/2-\kappa/8}$ intervals of length
$2^{-n}/\lambda=\delta$, since $6\eta n/N\le12\eta/\alpha<\kappa/8$.
Together with \eqref{ball} this contradicts Lemma~\ref{inc} as $N\to\infty$.
For the endpoint, use inclusion and let $\alpha\downarrow0$.
\end{proof}

\section{Graphs and translates}

\begin{corollary}\label{graph}
Let $f:[0,1]\to\R$ be bounded and Lebesgue measurable. The slopes
$a\in\R$ for which $\Pdim\{f(x)+ax:x\in E\}\le1/2$ on some measurable
$E\subset[0,1]$ of positive length form a set of packing dimension zero.
The set $E$ may depend on $a$.
\end{corollary}

\begin{proof}
Let $\mu$ be the image of Lebesgue measure under $x\mapsto(x,f(x))$.
Projection to the first coordinate gives $\mu(B(z,r))\le2r$, so summing
over covers gives $d_*(\mu)\ge1$. For $v>1/2$ cover the output set by
countably many compact sets of upper box dimension below $v$. Their
$p_a$-preimages cover the graph over $E$, so one has positive mass.
Thus $d_\mu(\theta)\le v$ for the direction of $(a,1)$. Let $v\downarrow1/2$
and apply Theorem~\ref{measures} with $t=1$ on each bounded slope interval,
where the parametrization is bi-Lipschitz.
\end{proof}

\begin{corollary}\label{translate}
Let $B,T\subset\R$ be compact with at least two points in $T$.
Suppose $B$ contains a translate of $xT$ for every $x\in[0,1]$.
If $\Pdim B=1/2$, then $\Pdim T=0$.
\end{corollary}

\begin{proof}
The set $K=\{(x,y):0\le x\le1,\ y+xT\subseteq B\}$ is closed as
an intersection of closed sets. Fixing $a\in T$ gives $y\in B-a[0,1]$,
so $K$ is compact. Its first coordinate covers $[0,1]$, giving
$\Hdim K\ge1$. For every $a\in T$ we have $p_a(K)\subseteq B$.
Theorem~\ref{sets} with $t=1$ gives the claim in the bounded slope chart.
\end{proof}

\noindent{\footnotesize\textbf{Provenance.}
This paper was developed and written with OpenAI Codex under Mack
Grenfell's direction. It has had no human mathematical review or peer
review. No formal verification or priority is claimed.\par}
\end{document}